\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,graphicx,booktabs}
\usepackage[margin=1in]{geometry}
\usepackage{hyperref}
\hypersetup{pdfauthor={Joshua Wicoff},pdftitle={A faithful five-chromatic unit-distance graph on 439 points},colorlinks=true,urlcolor=blue}
\title{A faithful five-chromatic unit-distance graph on 439 points}
\author{Joshua Wicoff\\\small Independent Researcher\\\small\href{https://orcid.org/0009-0004-8884-2305}{ORCID 0009-0004-8884-2305}}
\date{26 December 2026 \enspace\textperiodcentered\enspace Revised 29 December 2026}
\begin{document}
\maketitle

\begin{abstract}
We replace eleven points of Erik deNeve's G440 with ten midpoint reflections. The resulting 439 distinct points determine exactly 2,103 unit pairs. We give a five-coloring, a branching certificate excluding four colors and a four-coloring after each possible vertex deletion. Thus the full unit-distance graph of this point set has chromatic number five and is vertex-critical. All distance decisions use exact arithmetic in the 42nd cyclotomic field. The certificate stores only the branching vertices. A checker reconstructs the allowed children and every contradiction from the indexed graph.
\end{abstract}

The \emph{G439 reproducibility supplement} includes the starting data, colorings, proof generator and checkers. The compressed proof is supplied separately. References to numbered appendices are to that supplement.

\section{The finite result}

Given a finite set S in the Euclidean plane, let U(S) join distinct points exactly when their Euclidean distance is one. Thus the realization is faithful. Edges may cross, and crossings add no vertices. A k-coloring is a map to the integers from 0 through k $-$ 1 that separates the endpoints of every edge.

\textbf{Theorem.} For the ordered set S constructed in \S{}2, the graph G = U(S) has 439 vertices and 2,103 edges. Its chromatic number is five. For every vertex v, the chromatic number of G $-$ v is four.

Consequently, the minimum order of a five-chromatic unit-distance graph in the plane is at most 439. The construction uses one point fewer than Erik deNeve's G440, the smallest public example located in our search on 26 December 2026 (\S{}6). Banerjee has since reported a smaller example on 418 points~[10]. The exact minimum remains open. The result here concerns the order of a finite graph and does not change the lower bound on the chromatic number of the plane.

The proof has three finite parts. An exact enumeration determines the graph, explicit colorings give the upper bounds, and a verified branching tree rules out four colors. The exclusion on the full graph is essential. The deletion witnesses alone cannot establish it.

\section{Construction}

\subsection*{The starting points and the exchange}

Write $p_{0}$, \ldots{}, $p_{439}$ for Erik deNeve's G440 in the order of \texttt{tests/data/G440.k21} from \href{https://github.com/numbersandcode/Hadwiger-Nelson-Graph-Tools/tree/0211db4be23180928b27b4fdcfbcc40b335db437}{Hadwiger-Nelson Graph Tools}. \par\smallskip\noindent{\footnotesize\texttt{Commit: 0211db4be23180928b27b4fdcfbcc40b335db437}}\par
The supplement reproduces the 17,620-byte input as \texttt{mit440.k21}. Neither the old coloring nor a lower-bound proof for G440 is needed.\par{\footnotesize\noindent\texttt{SHA-256: ec96c3a0a527cbe0ee184fc6b1e7b9b6654f363f0ebb485ba36595beedaa6b52}}\par

Delete the following eleven original indices and place the survivors, in increasing original order, at positions 0 through 428 of the new list q.

\[
R=\{3,59,80,391,424,430,435,436,437,438,439\}.
\]

Append ten points in the order shown. Every u, v and w refers to the original list p. Each new point is the reflection of the third point in the midpoint of the first two. The last column gives the degree after the exchange.

\[
q_i=p_u+p_v-p_w,\qquad 429\leq i\leq 438.
\]

\begin{center}\begin{tabular}{lrrrr}\toprule
i & u & v & w & Degree\\\midrule
429 & 2 & 56 & 8 & 7\\
430 & 5 & 56 & 8 & 10\\
431 & 14 & 29 & 12 & 7\\
432 & 15 & 149 & 1 & 6\\
433 & 38 & 101 & 40 & 6\\
434 & 48 & 109 & 58 & 6\\
435 & 49 & 318 & 50 & 7\\
436 & 118 & 230 & 101 & 6\\
437 & 137 & 230 & 101 & 7\\
438 & 169 & 244 & 181 & 6\\
\bottomrule\end{tabular}\end{center}

The graph uses the order of q throughout. In particular, the later pin at vertex 59 refers to original position 61. Position 59 of p has been removed. The historical pool identifiers of the ten additions play no role in the graph. Of G440's 2,099 unit pairs, 63 disappear. The 67 unit pairs involving new points bring the total to 2,103.

\subsection*{Exact coordinates}

Identify the plane with the complex numbers. Fix $\zeta$ = exp(2$\pi$i/42), where i is the imaginary unit. The complex numbers representing the points lie in the cyclotomic field K = $\mathbb{Q}$($\zeta$). A K21 row consists of twelve integers in increasing power order followed by a color. For a row with coefficient polynomial A the point is A($\zeta$)/49, with real and imaginary parts as its Cartesian coordinates. The color does not enter A. The file header is \texttt{K21 42 12 49 n}, where n is the number of rows.

\[
\begin{aligned}
A(t)&=\sum_{r=0}^{11} a_r t^r,\\
\Phi_{42}(t)&=t^{12}+t^{11}-t^9-t^8+t^6-t^4-t^3+t+1,\\
K&\simeq\mathbb Q[t]/(\Phi_{42}(t)).
\end{aligned}
\]

Since the cyclotomic polynomial is irreducible and has degree $\varphi$(42) = 12, equality of points is exactly equality of their coefficient vectors. The exchange acts componentwise on those vectors with denominator 49 unchanged. Comparing the resulting vectors gives 439 distinct points of which exactly 429 occur in the original set. For example, $q_{430}$ $-$ $q_{435}$ = $-$1 and $q_{429}$ $-$ $q_{29}$ = $\zeta$. These identities check the signs and the two index systems.

\begin{figure}[htbp]
\centering\includegraphics[width=0.86\linewidth]{graph.pdf}
\caption{The 439 points with every unit pair drawn. The ten new points are ringed. Teal segments join a new point to a retained point. The single dark segment joins the two new points at indices 430 and 435. Intersections do not add vertices. The drawing uses rounded coordinates for display only.}
\end{figure}

\section{From coordinates to the graph}

\textbf{Lemma 1.} The ordered points in \S{}2 have exactly the indexed unit pairs in the file \texttt{graph} of the supplement's reconstruction.

\textbf{Proof.} For positions i $<$ j put D = $A_{i}$ $-$ $A_{j}$. Complex conjugation sends $\zeta$ to $\zeta^{41}$. Hence the squared distance is D($\zeta$)D($\zeta^{41}$)/2401. The minimal polynomial criterion gives

\[
\lVert q_i-q_j\rVert=1
\quad\Longleftrightarrow\quad
\big(D(t)D(t^{41})-2401\big)\bmod\Phi_{42}(t)=0.
\]

Enumerate all 96,141 unordered pairs. For each pair accumulate the product of difference coefficients at r and s in the coefficient of exponent r $-$ s modulo 42, subtract 2401 at exponent zero, and reduce by the displayed monic polynomial. This uses only integer arithmetic because $\zeta^{42}$ = 1. Include the pair if every coefficient of the remainder vanishes. Testing nonedges by the same rule is what establishes faithfulness.

\begin{center}\begin{tabular}{lrr}\toprule
Endpoints & Pairs tested & Unit pairs\\\midrule
Both retained & 91,806 & 2,036\\
One retained, one added & 4,290 & 66\\
Both added & 45 & 1\\
\textbf{Total} & \textbf{96,141} & \textbf{2,103}\\
\bottomrule\end{tabular}\end{center}

The only edge between new points is (430, 435). The ten degrees in \S{}2 sum to 68, accounting for the 66 mixed edges and two ends of the remaining edge. The full degree range is 6 to 24.

Write \texttt{439 2103} and LF. Then write each pair as \texttt{i j} and LF with 0 $\leq$ i $<$ j $\leq$ 438, in increasing numeric order by i and then j. Use ASCII decimal, one space, no leading zeros or trailing spaces, and LF even on the last line. The first pair is (0, 8) and the last is (430, 435). The two SHA-256 values below identify the 15,800-byte file and its 15,791-byte body, respectively.

{\footnotesize
\begin{verbatim}
c2e05efebbcc7c90d7f56fdd7bf5e0617fcfeff9df37d27a5c2a52712d3bc0a7  graph
d29891eaecd1337dc6f23e1b405ff422d3369247bb66e78a0e7f225099c410f1  pairs-only.txt
\end{verbatim}
}

The resulting ordered list has the two fingerprints above. Appendix B of the supplement implements the calculation in \texttt{verify.cjs}. This completes the finite test. $\square$

\textbf{Cross-checks.} A separate field calculation compared rational polynomial arithmetic with real algebraic coordinates on all pairs. A trace check instead set B = D($\zeta$)D($\zeta^{41}$) $-$ 2401 and tested the field trace of $B^{2}$ from K to $\mathbb{Q}$. Each embedding sends B to a real number because it sends $\zeta$ to another primitive root and commutes with conjugation. Thus the trace is a sum of real squares and vanishes exactly when B = 0. Both checks recovered the same indexed edge set. Neither calculation decides the four-color question.

\section{Coloring witnesses}

\textbf{Lemma 2.} The graph admits a five-coloring, and each graph obtained by deleting one vertex admits a four-coloring.

\textbf{Proof.} Read the following digits consecutively in q order, removing the line breaks. Each line except the last contains 64 digits. The five class sizes, starting at color 0, are 106, 100, 100, 71 and 62. Comparing both digits at each of the 2,103 edges gives no equality.

{\footnotesize
\begin{verbatim}
2024221134142123443332410142302432104314032244313213324402212323
2302402043210410140010232240220232231013114134340133101240233001
0124213041313200234021343424321332121110302112024442001042034034
2000222012312130132320443021203134031214210420223134042342143030
4432401414103012231412010341422240111213412102420102131202012340
2210201230414410110324102310123102321240110031013002211123020410
3010211120201003320011023011220001020010100101100000000
\end{verbatim}
}

For each v from 0 through 438, row v of \texttt{deletion.txt} has a period precisely at column v and colors 0 through 3 at the other 438 columns. Appendix E of the supplement contains these 439 rows in order. Require the row and column counts and the unique omission before testing the edges. Keep the original labels and compare the two characters on every edge avoiding v.

\[
\sum_{v\in V(G)} |E(G-v)|=(439-2)\,2103=919\,011.
\]

Each edge is absent from its two endpoint rows only. All 919,011 comparisons separated their endpoints. This proves both upper bounds. $\square$

\section{Excluding four colors}

\subsection*{Root and propagation}

\textbf{Lemma 3.} If the tree verifier described below accepts on G with four colors, G has no proper four-coloring.

\textbf{Proof.} First check the edges (29, 59), (29, 98) and (59, 98) in the graph from Lemma 1. Any proper coloring into $\{0,1,2,3\}$ gives these vertices distinct colors. A permutation of the four names sends the three colors in order to 0, 1 and 2, with the unused name on the triangle sent to 3. This holds even if only three colors appear on the graph. The pinning therefore retains a representative of every possible coloring up to color permutation.

Give each vertex x a list L(x) initially equal to the four colors. Fix the three pins in order to their prescribed singleton lists. To fix x to c, first test that c belongs to the current list. A failed membership test is a contradiction. An already propagated matching singleton needs no change. Otherwise replace L(x) by $\{c\}$, and propagate its consequences.

Whenever a list becomes a singleton, remove its color from every neighbor's list. Process newly formed singletons as well, stopping at an empty list or when none remains to be processed. A neighbor that is already fixed is subject to the same test. Two adjacent equal singletons therefore cause a contradiction. The process terminates because lists only shrink. Propagation between successive pins is valid by the same argument.

Every proper extension of the assignments uses the singleton color and avoids it on all neighbors. Induction over list deletions shows that propagation preserves all such extensions. A conflict has none. The verifier never treats a lack of further forced moves as a contradiction.

\subsection*{A state-dependent preorder grammar}

Read the following header as ASCII with a single terminal LF. Check the format name, n, m, k, pin indices and all three edges against the intended graph and invocation. The graph's full byte identity is checked separately in \S{}3.

{\footnotesize
\begin{verbatim}
UGTREE1 439 2103 4 29 59 98
\end{verbatim}
}

After the header, each word contains one unsigned 16-bit little-endian vertex index. A conflicting state is represented by the empty string. Every nonconflicting state must consume a pivot word v with 0 $\leq$ v $<$ 439 and at least two colors in L(v). For each color of L(v) in increasing order, read one child tree with v fixed to that color. Use the parent's unchanged lists to start each child. There are no arities, colors or leaf markers in the stream. In particular a missing word does not denote a leaf.

{\footnotesize
\begin{verbatim}
close(state):
    propagate every pending singleton
    if a conflict was derived: return
    if every list is a singleton: reject
    v = read_exactly_two_bytes_as_uint16_le()    # reject short input
    require 0 <= v < n and |L(v)| >= 2
    for c in increasing order in L(v):
        child = copy(state)
        restrict child at v to c and queue v
        close(child)

close(pinned_root)
require clean end of file
\end{verbatim}
}

A complete assignment without conflict has no legal pivot, so neither extra bytes nor early EOF can close it. A malformed pivot, copy error allowing state to leak between siblings, skipped color, unjustified terminal, trailing byte or I/O failure invalidates the check. The verifier determines each node's arity from the lists, independently of the generator's choice of vertex.

At a valid pivot the possible extensions partition according to the color of that vertex. All classes are traversed, including those that immediately contradict a forced color. Each step fixes at least one previously unfixed vertex. Inducting from the conflict leaves of the finite tree, successful closure of every child implies that the parent has no extension. At the pinned root, color symmetry now gives the claim. $\square$

\subsection*{The certificate for G}

\textbf{Lemma 4.} The indexed graph of Lemma 1 has no proper four-coloring.

\textbf{Computer-assisted proof.} Generate the proof stream with the deterministic source in Appendix C of the supplement, following \S{}3 of that supplement. Alternatively, verify a supplied stream directly by \S{}2 of the supplement. The SHA-256 below identifies the raw stream. Its body begins \texttt{0c 01}, giving pivot 268. At the root this vertex is adjacent to 29 and to neither of the other two pins. Propagation at the root leaves only the three pins with singleton lists. The children of the first pivot therefore correspond to colors 1, 2 and 3, in order.

{\footnotesize
\begin{verbatim}
32eb179e32e45d3be5b40739c57ee539db89ffd521c86fefe7bdd67ab8564fd5  tree.ugp
\end{verbatim}
}

The generator chooses a triangle of maximum degree sum. Here the three degrees are 24, 22 and 23. It then gives preference to short lists on high-degree vertices. These heuristics determine the bytes to be regenerated. Soundness depends only on checking the pins, pivots, all colors and derived conflicts. In particular a checker need not implement the heuristics.

The original computation records two successful complete traversals. The sequential checker copies the list array and uses a first-in, first-out queue with no subdivision information. The other checker uses a stack and reconstructs the upper eight branching levels. It assigns each of the 1,042 open subtrees a disjoint interval of the stream, checks the subtree from its reconstructed state and demands exact consumption of the interval. It also checks the number of intervals and coverage of the entire stream. A length hint cannot discharge an open case.

\begin{center}\begin{tabular}{lr}\toprule
Quantity & Value\\\midrule
Branch pivots & 196,706,221\\
Contradiction leaves & 196,711,724\\
Maximum number of pivots on a path & 56\\
Header bytes & 28\\
Total uncompressed bytes & 393,412,470\\
\bottomrule\end{tabular}\end{center}

Both programs reported the same pivot and conflict counts. The sequential checker also reported the depth. In a separate internal replay, the generator reproduced the same uncompressed stream. Two additional implementations then consumed it in full without using subdivision hints. One copied a forbidden-color array for each child, while the other recomputed choices from colored neighbors and undid assignments on a trail. Both found 196,700,719 binary and 5,502 ternary pivots. There were no four-way pivots. A fifth verifier written in C\# reproduced these counts from the distributed stream using disjoint ranges. All five checks concern one shared proof.

For a direct check of the initial path, follow the smallest legal color at each pivot. The first 24 pivots are given below. After those choices, propagation can give the neighbors 122, 130, 98 and 129 of vertex 128 the colors 0, 1, 2 and 3, respectively. This leaves no color at 128. The order of propagation may affect which conflict is found first.

{\footnotesize
\begin{verbatim}
268 265 110 344 241 106 259 84 345 257 357 325
358 369 250 339 91 273 341 388 354 368 13 170
\end{verbatim}
}

The byte count is 28 + 2 $\times$ 196,706,221. The leaf count is 1 + 196,700,719 + 2 $\times$ 5,502. These identities check the totals. The exhaustive verification under Lemma 3 establishes the lower bound. $\square$

\textbf{Proof of the theorem.} Lemma 1 fixes the faithful graph. Lemmas 2 and 4 give $\chi$(G) = 5. If G $-$ v admitted a three-coloring, a fourth color used only at v would give a proper four-coloring of G. Thus $\chi$(G $-$ v) $\geq$ 4, and Lemma 2 gives equality for every v. Restricting a deletion coloring also colors any proper induced subgraph with at most four colors. This establishes vertex-criticality. $\square$

\section{Comparison and provenance}

\subsection*{Dated public comparison}

In a search on 26 December 2026 Pacific time, the smallest public example we located was \href{https://github.com/numbersandcode/440-Vertex-Hadwiger-Nelson-5-Chromatic-Graph}{Erik deNeve's G440}, with 440 vertices and all 2,099 unit pairs. The \href{https://mathworld.wolfram.com/deNeveGraphs.html}{MathWorld entry} dates the public announcement to 27 November and its smallest-example statement to 30 November 2026. We also checked the \href{https://mathworld.wolfram.com/Hadwiger-NelsonProblem.html}{Hadwiger--Nelson table} and the \href{https://dustingmixon.wordpress.com/2026/01/17/polymath16-eighteenth-thread-back-with-a-new-conjecture/}{Polymath16 discussion} with comments visible through 25 December. The present construction uses one fewer point than G440. The search does not establish priority.

A separate construction reported by Electric and Magic in the Polymath16 discussion retains the 440 points and omits 18 unit pairs, giving 2,081 edges. The present graph uses all 2,103 unit pairs. We make no claim for the smallest edge count. A separate \href{https://github.com/viftode4/slime-g440del-public}{G440 deletion sweep} dated 24 December tested 80 single-vertex deletions. Its \href{https://github.com/viftode4/slime-g440del-public/actions/runs/51596606203}{run logs} reported a four-colorable instance in each case. No smaller five-chromatic graph was reported in that run.

\subsection*{Independent check and subsequent work}

Wolfram MathWorld lists this construction as the \emph{Wicoff graph}~[9]. On 28 December 2026, H.\ C.\ Silva Filho reported verifying the branching certificate in \S{}5 with a checker he wrote from the published description, using none of the project's code~[5, 9]. His checker reproduced the 196,706,221 branching steps, 196,711,724 contradiction leaves and maximum depth of 56. This check covers the exclusion of four colors for the supplied graph. It does not by itself verify the exact unit pairs or the deletion colorings. On 29 December he also reported recovering the same point set in separate searches starting from the Pegg--Filho graphs PF2, PF4 and PF5~[9].

On 29 December 2026, Abhimanyu Banerjee posted a preprint reporting a faithful five-chromatic graph on 418 points~[10]. As Banerjee observes, such an example cannot be obtained simply by deleting points from G439. Every proper subset inherits a four-coloring from a single-vertex deletion.

\subsection*{Attribution}

Erik deNeve developed the exchange method used here and supplied G440. Our contribution is the specific eleven-for-ten exchange, the resulting graph and its certificates. He traces G440 to Chandan Shukla's 557-point graph~[8] and the heptagon constructions of Jan Kristian Haugland, King Tat Wong and Sergi Gal\'an. Aubrey de Grey established the five-color lower bound for the plane. Marijn Heule and Benjamin Przybocki obtained a 449-vertex example in the same cyclotomic field~[4]. Their \href{https://arxiv.org/abs/2611.28518v2}{revised paper with Erik de Neve} describes a different 440-vertex graph with 2,106 edges. We use the 2,099-edge graph throughout. Appendix D preserves deNeve's 2026 MIT notice for the source data.

\subsection*{Research contributions}

Joshua Wicoff directed the project. OpenAI GPT models performed the computational search, developed the argument, implemented and checked the certificates, reviewed sources and drafted the manuscript. The checks made before the first release were internal. Silva Filho's subsequent independent check is described above.

\subsection*{Data, software and terms}

The supplement contains the exact graph, coloring witnesses, verifier sources and a regeneration procedure. The proof archive contains the compressed branching tree. Run the full check described in the supplement to reproduce the exclusion of four colors.

\par\noindent\url{https://joshuawicoff.com/unit-distance-439/}

This revision updates the attribution and comparison and records the independent check. The theorem, proof, supplement and \href{https://github.com/jowicoff/unit-distance-439/releases/tag/v1.0}{v1.0 release files} are unchanged.

Original text, figure, witness data and certificate are available under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0} where rights apply. Original code is available under MIT. The G440 input retains its upstream MIT terms.

\subsection*{Reproducing the result}

Extract the supplement and proof archives in one empty directory. Run the following from that directory using Python 3.9 or later, Node.js 24 and PowerShell 7. The supplement also gives a C++17 route to check the tree sequentially without PowerShell.

{\footnotesize
\begin{verbatim}
python audit.py
node inflate.cjs
pwsh -NoProfile -File replay.ps1 -Workers 4
\end{verbatim}
}

The first command checks the geometry, graph, colorings and two formula encodings. The second checks both hashes and expands the tree. Only the third command checks every branch. Require the pivot, conflict and depth totals in \S{}5. A shorter check cannot certify the lower bound.

\subsection*{References and source data}

\noindent{}[1] E. deNeve. \href{https://github.com/numbersandcode/440-Vertex-Hadwiger-Nelson-5-Chromatic-Graph}{G440, a 5-chromatic unit-distance graph with 440 vertices}. Public announcement, 27 November 2026.

\noindent{}[2] E. deNeve. \href{https://github.com/numbersandcode/Hadwiger-Nelson-Graph-Tools/tree/0211db4be23180928b27b4fdcfbcc40b335db437}{Hadwiger-Nelson Graph Tools}. Input file and revision in \S{}2.

\noindent{}[3] A. D. N. J. de Grey. \href{https://arxiv.org/abs/1804.02385}{The chromatic number of the plane is at least 5}. 2018.

\noindent{}[4] M. J. H. Heule and B. Przybocki. \href{https://arxiv.org/abs/2611.28518v1}{From two heptagrams to a 449-vertex 5-chromatic unit-distance graph}. 2026.

\noindent{}[5] Wolfram MathWorld. \href{https://mathworld.wolfram.com/deNeveGraphs.html}{deNeve Graphs} and \href{https://mathworld.wolfram.com/Hadwiger-NelsonProblem.html}{Hadwiger--Nelson Problem}. Consulted 26 December 2026. The deNeve entry was checked again on 29 December 2026.

\noindent{}[6] D. G. Mixon, host. \href{https://dustingmixon.wordpress.com/2026/01/17/polymath16-eighteenth-thread-back-with-a-new-conjecture/}{Polymath16, eighteenth thread}. G440 and subsequent discussion, 2026.

\noindent{}[7] SLIME. \href{https://github.com/viftode4/slime-g440del-public}{G440 vertex-deletion sweep}, 24 December 2026. \href{https://github.com/viftode4/slime-g440del-public/actions/runs/51596606203}{Workflow run 51596606203}.

\noindent{}[8] C. Shukla. \href{https://doi.org/10.5281/zenodo.23841693}{A Moser-spindle-free 5-chromatic unit-distance graph on 557 vertices in the plane}. Dataset, version 4, October 2026. Zenodo. \texttt{10.5281/zenodo.23841693}.

\noindent{}[9] E. W. Weisstein. Wolfram MathWorld. \href{https://mathworld.wolfram.com/WicoffGraph.html}{Wicoff Graph}. Includes reports by H.\ C.\ Silva Filho dated 28 and 29 December 2026.

\noindent{}[10] A. Banerjee. \href{https://hexagonmath.org/2612.11008v1}{A faithful five-chromatic unit-distance graph on 418 points}. 29 December 2026. \texttt{hexagon:2612.11008v1}.

\end{document}